\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,booktabs,verbatim,xcolor,hyperref,enumitem}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,
  pdftitle={On the Rationality of Reciprocal Mersenne Subsums: Carry Pinning, Quasi-Polynomial Certificates, and Exact Computation},
  pdfauthor={C. M. Hong}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\providecommand{\lcm}{\operatorname{lcm}}
\title[On the rationality of reciprocal Mersenne subsums]{On the Rationality of Reciprocal Mersenne Subsums:\\ Carry Pinning, Quasi-Polynomial Certificates,\\ and Exact Computation}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{}

\begin{document}

\begin{abstract}
Erd\H{o}s asked whether $\sum_{n\in A}1/(2^n-1)$ is irrational for every infinite $A\subseteq\mathbb N$.  We study the target $\frac12$ through a binary carry calculus in which each carry is the floor of a binary tail, and is \emph{pinned} once a finite window of already-known data determines it.  For the finite truncations $w_n^{(r)}=\sum_{j\le r}2^{-jn}$ we prove the exact carry bound $\lfloor(r-1)/2\rfloor$, reduce representability to a finite prefix check, and show that the required windows have length $\exp(O((\log r)^2\log\log r))$.  Exact certificates show that $\frac12$ is representable at every order $2\le r\le30$; to our knowledge, the orders $23\le r\le30$ are new.  For the full series, pinning defines an explicit candidate support $A_*$: if the process never stalls, then $\sum_{n\in A_*}1/(2^n-1)=\frac12$, which would answer Erd\H{o}s's question negatively.  The process runs to depth $10^8$ without a stall.  We prove that the pinning lookahead is, up to $O(\log k/\log\log k)$, the length of a run of equal digits of the support.  Hence the process decodes every run-regular representation, never stalls for almost every target with respect to the natural Bernoulli measure on the achievement set, and non-stalling at $\frac12$ is, up to a mild regularity condition, equivalent to $\frac12$ being a subsum.  The calculus applies at every rational target.  A survey of $354$ rationals with small denominators rigorously excludes $62$ of them and finds all others either finite subsums or, in runs to depth $10^6$, with window, carry and density statistics closely matching those of $\frac12$, and $500$ random prefixes yield $500$ dyadic candidates with no stall through depth $10^6$; this supports a universality conjecture.  We also show that the base $2$ is critical, that dilation-closed supports give transcendental sums, and that pointwise divisor-count bounds cannot prove non-stalling without prime pairs.
\end{abstract}

\maketitle

\section{Introduction}

Erd\H{o}s Problem~257 \cite{EP257,Erdos88} asks whether
\[
X_A:=\sum_{n\in A}\frac1{2^n-1}
\]
is irrational for every infinite $A\subseteq\mathbb N$.  Erd\H{o}s proved this for $A=\mathbb N$ \cite{Erdos48} and for pairwise coprime supports with $\sum_{a\in A}1/a<\infty$, adding that coprimality can be removed by a more complicated argument that he did not print \cite[p.~222]{Erdos68}, while recording the expectation that rational examples might exist in general \cite[p.~222]{Erdos68}.  If the stronger, unprinted statement holds, a rational value of the sum requires $\sum_{a\in A}1/a=\infty$; the candidate support of Section~6, which has density $1/2$, is consistent with this.  Tao and Ter\"av\"ainen proved irrationality when $A$ is the set of primes \cite[Theorem~1.3 and Section~5]{TT}, noting that a similar argument handles the prime powers \cite[Section~1.3]{TT}, Luca and Tachiya treated eventually periodic coefficient sequences \cite{LT}, and Cook obtained a weighted support criterion \cite{CookSupport}.  The set $C_2=\{X_A:A\subseteq\mathbb N\}$ is a fat Cantor set of measure $1$, which makes rational membership plausible but not automatic \cite{KovacBlog,BDE}; Kova\v{c} and Tao obtained rational values after perturbing the problem \cite{KT}.  The universal problem remains open.

We study the target $\frac12$.  Every representation is unique, and writing $X_A=\sum_mf_A(m)2^{-m}$ with $f_A(m)=\#\{a\in A:a\mid m\}$ turns representability into a recurrence between the digits of $A$ and a sequence of integer carries.  Each carry is the floor of a binary tail.  The organizing idea of the paper is that a carry is often \emph{pinned}: a finite window of data that is already known determines it.

\subsection*{Main results}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Finite orders.}  For the truncations $w_n^{(r)}=\sum_{j=1}^r2^{-jn}$ we prove the exact carry bound $C_r=\lfloor(r-1)/2\rfloor$ and reduce representability to a finite prefix check controlled by a pinning length $\ell_r$ (Theorem~\ref{thm:pin}).  Support-independent reset positions give $\ell_r\le\exp(O((\log r)^2\log\log r))$ (Theorem~\ref{thm:quasi}).  Between consecutive resets, carries propagate without any window analysis, which gives a second reduction controlled by the reset gap (Theorem~\ref{thm:prop}).  Exact certificates show that $\frac12$ is representable at every order $2\le r\le30$ (Theorem~\ref{thm:main}); to our knowledge the orders $23\le r\le30$ are new, and $3\le r\le22$ was certified independently by Cook.
\item \emph{An explicit candidate.}  For the full series, pinning defines one greedy support $A_*$, and if the process never stalls then $X_{A_*}=\frac12$ (Theorem~\ref{thm:c2}).  The process runs to $10^8$ without a stall (Conjecture~\ref{conj}).
\item \emph{The process is a faithful decoder.}  The pinning lookahead is a run length of the support (Theorem~\ref{thm:runs}).  Consequently the process recovers every run-regular representation (Corollary~\ref{cor:decode}) and never stalls for almost every target with respect to the natural Bernoulli measure (Theorem~\ref{thm:ae}); the rationals are null for this measure.  Up to a mild regularity condition, Conjecture~\ref{conj} is therefore equivalent to $\frac12\in C_2$ itself.
\item \emph{Universality.}  The calculus applies at every rational target (Proposition~\ref{prop:target}).  A survey of $354$ rationals and of $500$ random prefixes (Proposition~\ref{prop:freeprefix}) finds only shallow failures, finite subsums and non-stalling runs whose statistics closely match those of $\frac12$, which supports Conjecture~\ref{conj:univ}.
\item \emph{Structure and barriers.}  The base $2$ is critical between interval-like and Cantor-like subsum sets (Proposition~\ref{prop:critical}).  Dilation-closed supports give transcendental sums (Proposition~\ref{prop:mahler}).  Pointwise divisor-count bounds cannot prove non-stalling without prime pairs in dyadic intervals (Proposition~\ref{prop:barrier}), and long runs can be excluded only through parity (Proposition~\ref{prop:parity}).
\end{enumerate}

\subsection*{Prior work}
Several elementary foundations also occur independently in Cook's public research record for Problem~257 \cite{CookSurface}: uniqueness of greedy expansions, the parity obstruction to finite representations, the compactness step, the measure of $C_2$, and a finite-decision procedure that certifies $3\le r\le22$.  We claim no priority for these ingredients or for that range.  The proofs here are self-contained, and Cook's record is used for attribution and comparison only.  The reset theorem uses a finite-interval Bonferroni estimate of Jacobsthal type with a growing number $\kappa\asymp\log r$ of forbidden classes per prime.  The underlying sieve principle is standard \cite{Iwaniec,HajduSaradha,ZillerMorackTheory,KKJacob,FordSieved,NguyenFiniteWindow}, and only its application to this problem is claimed as new.

\subsection*{Organization}
Sections~\ref{sec:finite-orders}--\ref{sec:cert} treat the finite orders, Section~\ref{sec:open} the full series, Section~\ref{sec:targets} other rational targets, Section~\ref{sec:typical} the decoder theorem, and Section~\ref{sec:barriers} structural remarks and barriers.

\section{Achievement sets and finite-order truncations}\label{sec:finite-orders}
For $r\ge1$ put
\[
w_n^{(r)}=\sum_{j=1}^r2^{-jn},
\qquad w_n^{(\infty)}=\frac1{2^n-1}.
\]
We say that $1/2$ is \emph{representable at order $r$} if there are digits $\varepsilon_n\in\{0,1\}$ such that
\[
\sum_{n\ge1}\varepsilon_n w_n^{(r)}=\frac12.
\]

\begin{theorem}[Compactness]\label{thm:compact}
If $1/2$ is representable at order $r$ for infinitely many $r$, then there is an infinite $A\subseteq\mathbb N$ with
\[
\sum_{n\in A}\frac1{2^n-1}=\frac12.
\]
\end{theorem}

\begin{theorem}[Finite orders]\label{thm:main}
For every $2\le r\le30$, $1/2$ is representable at order $r$, and the representing set is infinite and unique.
\end{theorem}

\begin{lemma}[Uniqueness]\label{lem:unique}
Let $2\le r\le\infty$, where $w^{(\infty)}_n=1/(2^n-1)$. For every $n$, $\sum_{k>n}w_k^{(r)}=\sum_{j=1}^r\frac{2^{-jn}}{2^j-1}<w_n^{(r)}$. Hence representations at order $r$ are unique, and the greedy algorithm finds one if it exists.
\end{lemma}
\begin{proof}
Summing the geometric series gives the identity. The inequality holds termwise, and strictly for $j\ge2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compact}]
Let $r_1<r_2<\cdots$ be orders with representations $\varepsilon^{(i)}$. By compactness of $\{0,1\}^{\mathbb N}$ we may pass to a subsequence converging coordinatewise to $\varepsilon$. For fixed $N$, $\sum_{n\le N}\varepsilon^{(i)}_nw^{(r_i)}_n\to\sum_{n\le N}\varepsilon_n/(2^n-1)$. The tails are at most $\sum_{n>N}1/(2^n-1)$ uniformly in $i$, so $\sum_n\varepsilon_n/(2^n-1)=1/2$. A finite sum of the numbers $1/(2^n-1)$ has odd denominator, so the support $A=\{n:\varepsilon_n=1\}$ is infinite.
\end{proof}

\begin{lemma}[Representations are infinite]\label{lem:infinite}
For $2\le r\le\infty$, every set $A$ with $\sum_{n\in A}w^{(r)}_n=1/2$ is infinite.
\end{lemma}
\begin{proof}
For $r=\infty$, a finite sum of numbers $1/(2^n-1)$ has odd denominator. For finite $r$, suppose $A$ is finite with largest element $n$, and write $\sum_{n'\in A}w^{(r)}_{n'}=\sum_mD_m2^{-m}$, where $D_m$ counts the pairs $(n',j)$ with $n'\in A$, $1\le j\le r$ and $jn'=m$. Then $D_m=0$ for $m>rn$, and $D_{rn}=1$, because any other pair with $jn'=rn$ has $j<r$ and hence $n'>n$. Multiplying $1/2=\sum_{m\le rn}D_m2^{-m}$ by $2^{rn}$ and reducing modulo $2$ gives $D_{rn}\equiv0$, a contradiction.
\end{proof}

\begin{remark}
Lemma~\ref{lem:unique}, Lemma~\ref{lem:infinite} and Theorem~\ref{thm:compact} are elementary. They also appear, independently and with a quantitative form of the compactness bound, in Cook's research record \cite{CookSurface}.
\end{remark}

\subsection{Achievement-set context}
Write
\[
E=\sum_{n\ge1}\frac1{2^n-1}=1.6066951\ldots,
\qquad
C_2=\left\{\sum_{n\in A}\frac1{2^n-1}:A\subseteq\mathbb N\right\}.
\]
By Lemma~\ref{lem:unique}, addresses in $C_2$ are unique.  The set $C_2$ is a Cantor set of
Lebesgue measure $1$; this measure computation was recorded by Kova\v{c} and also appears,
with formal checks of the corresponding achievement-set statements, in Cook's public record
\cite{KovacBlog,CookSurface}.  Thus measure alone does not decide rational membership.  By
Lemma~\ref{lem:infinite}, any representation of $1/2$ would be infinite.

\subsection{Carry form}
Fix $r\ge2$. For a digit sequence $\varepsilon$ with $\varepsilon_1=0$ put
\[
S_m=\sum_{\substack{2\le j\le r\\ j\mid m}}\varepsilon_{m/j},\qquad d_r(m)=\#\{2\le j\le r:j\mid m\}\ \ (\text{so }S_m\le d_r(m)).
\]
Then $\sum_n\varepsilon_nw^{(r)}_n=\sum_{m\ge1}(\varepsilon_m+S_m)2^{-m}$. Also $1/2=\sum_{m\ge2}2^{-m}$, and $\varepsilon_1=0$ is forced because $w_1^{(r)}>1/2$ for $r\ge2$.

\begin{lemma}[Carry form]\label{lem:carry}
$\varepsilon$ represents $1/2$ at order $r$ if and only if there are bounded integers $c_m\ge0$ ($m\ge2$) with $c_2=0$ and
\begin{equation}\label{eq:E}
\varepsilon_m+S_m+c_{m+1}=1+2c_m\qquad(m\ge2).
\end{equation}
In that case $A$ is infinite (Lemma~\ref{lem:infinite}), $c_m=\lfloor(S_m+c_{m+1})/2\rfloor$, $\varepsilon_m=1-((S_m+c_{m+1})\bmod2)$, and $c_m=\bigl\lfloor\sum_{t\ge0}S_{m+t}2^{-(t+1)}\bigr\rfloor$.
\end{lemma}
\begin{proof}
If \eqref{eq:E} holds with bounded $c$, multiply by $2^{-m}$ and sum over $2\le m\le M$. The sum telescopes to $\sum_{m=2}^M(\varepsilon_m+S_m)2^{-m}=\sum_{m=2}^M2^{-m}+c_2/2-c_{M+1}2^{-M}$, and letting $M\to\infty$ gives the claim. Conversely, given a representation, define $c_m=2^{m-1}\sum_{k\ge m}(\varepsilon_k+S_k-1)2^{-k}$. This is an integer because the full sum vanishes, it is bounded because $S$ is bounded, and it satisfies \eqref{eq:E}. The formulas for $c_m$ and $\varepsilon_m$ follow from \eqref{eq:E} with $\varepsilon_m\in\{0,1\}$. Finally, $c_m=X-\sum_{i\ge0}(1-\varepsilon_{m+i})2^{-(i+1)}$ with $X=\sum_{t\ge0}S_{m+t}2^{-(t+1)}$, and the subtracted sum lies in $[0,1)$ because $A$ is infinite, so $c_m=\lfloor X\rfloor$.
\end{proof}

\section{The pinning reduction}\label{sec:pin}

This section reduces each order $r$ to a check on a prefix of length about $\ell_r$, a quantity that is small in practice ($\ell_{30}=1949$, while $L_{30}\approx2.3\cdot10^{12}$). Fix $r\ge2$ and write $L_r=\lcm(2,\dots,r)$. Put
\[
d_r(k)=\#\{2\le j\le r:j\mid k\},\qquad X_k=\sum_{i\ge0}S_{k+i}\,2^{-(i+1)},\qquad W^{(\ell)}_k=\sum_{i<\ell}S_{k+i}\,2^{\ell-1-i},
\]
so that $0\le S_k\le d_r(k)$ and $d_r$ is $L_r$-periodic. Let $\overline{X}_k$ be $X_k$ with every $S$ replaced by $d_r$, and put $C_r=\max_k\lfloor\overline{X}_k\rfloor$.

\begin{lemma}[Carries are floors]\label{lem:floor}
For any digit sequence with $\varepsilon_1=0$, the numbers $c_k:=\lfloor X_k\rfloor$ satisfy $0\le c_k\le C_r$, $c_k=\lfloor(S_k+c_{k+1})/2\rfloor$, and more generally $c_k=\lfloor(W^{(\ell)}_k+c_{k+\ell})/2^\ell\rfloor$ for every $\ell\ge1$. For a representation of $1/2$ these are the carries of Lemma~\ref{lem:carry}.
\end{lemma}
\begin{proof}
$X_k=(W^{(\ell)}_k+X_{k+\ell})/2^\ell$, and $\lfloor(n+x)/q\rfloor=\lfloor(n+\lfloor x\rfloor)/q\rfloor$ for integers $n\ge0$, $q\ge1$ and real $x\ge0$. The bound holds because $X_k\le\overline{X}_k$. The last sentence is the final formula of Lemma~\ref{lem:carry}.
\end{proof}

\begin{lemma}[The carry bound]\label{lem:Cr}
$C_r=\lfloor(r-1)/2\rfloor$ for every $r\ge2$, and the maximum is attained at $k\equiv0\pmod{L_r}$.
\end{lemma}
\begin{proof}
Grouping by $j$, $\overline{X}_k=\sum_{j=2}^r2^{-(a_j+1)}/(1-2^{-j})$ with $a_j=(-k)\bmod j$. Each term is at most its value at $a_j=0$, and all $a_j$ vanish when $L_r\mid k$. Hence
\[
C_r=\Bigl\lfloor\sum_{j=2}^r\frac{2^{j-1}}{2^j-1}\Bigr\rfloor=\Bigl\lfloor\frac{r-1}2+\delta_r\Bigr\rfloor,\qquad\delta_r=\sum_{j=2}^r\frac1{2(2^j-1)}\in\bigl[\tfrac16,\,0.3034\bigr).
\]
Since $(r-1)/2$ is an integer or a half-integer and $\delta_r<1/2$, the floor equals $\lfloor(r-1)/2\rfloor$.
\end{proof}

\begin{lemma}[Pinning]\label{lem:pin}
Let $W,C\ge0$ be integers. The value $\lfloor(W+c)/2^\ell\rfloor$ is the same for all $0\le c\le C$ if and only if $W\bmod2^\ell\le2^\ell-1-C$. In that case we call the window \emph{pinned}; otherwise it is \emph{saturated}.
\end{lemma}

So if the window $S_k,\dots,S_{k+\ell-1}$ is not $C_r$-saturated, then $c_k=\lfloor W^{(\ell)}_k/2^\ell\rfloor$, whatever the digits beyond the window are.

\begin{lemma}[Saturated windows]\label{lem:sat}
Let $\kappa_k,\dots,\kappa_e\ge0$ be caps and $C\ge1$. There are integers $0\le s_i\le\kappa_i$ with $W=\sum_{i=k}^e s_i2^{e-i}$ satisfying $W\bmod2^{e-k+1}\ge2^{e-k+1}-C$ if and only if the recursion $g_{e+1}=C$, $g_i=\lfloor(\kappa_i+g_{i+1})/2\rfloor$ satisfies $g_i\ge1$ for all $k\le i\le e$.
\end{lemma}
\begin{proof}
Saturation means $W\equiv-s\pmod{2^{e-k+1}}$ for some $1\le s\le C$. Build the window from the right, with state $t_{e+1}=s-1$ and $t_i=(s_i+t_{i+1}-1)/2$, which must be a non-negative integer; by induction on suffixes this is equivalent to saturation. From a state $t$ the admissible $s_i\in[0,\kappa_i]$ lead exactly to the states $\lfloor t/2\rfloor,\dots,\lfloor(\kappa_i+t-1)/2\rfloor$. By induction the set of reachable states at position $i$ is $\{0,\dots,g_i-1\}$, which is non-empty if and only if $g_i\ge1$.
\end{proof}

Let $\ell_r$ be the length of the longest $C_r$-saturated window for the caps $\kappa=d_r$, taken over all right ends modulo $L_r$. Lemma~\ref{lem:sat} makes $\ell_r$ computable by a one-dimensional recursion.

\begin{lemma}[Finiteness]\label{lem:chain}
$\ell_r<L_r+r$.
\end{lemma}
\begin{proof}
Write $B=L_r$. For $1\le a\le r$ we have $d_r(tB+a)=d(a)-1$, where $d$ is the divisor function; in particular $d_r(tB+1)=0$. For a saturated run to pass through $tB+1$ we need $g_{tB+2}\ge2$, and inductively $g_{tB+a}\ge\gamma_a$ with $\gamma_2=2$ and $\gamma_{a+1}=2\gamma_a-d(a)+1$. Since $d(a)\le a$, induction gives $\gamma_a\ge a$. On the other hand $g_i\le\max(C,\max_k d_r(k))\le r-1$ throughout. So no saturated window contains $[tB+1,tB+r]$, and every saturated window is shorter than $B+r$.
\end{proof}

\begin{theorem}[Pinning reduction]\label{thm:pin}
Fix $r\ge2$, put $\ell=\ell_r$, $C=C_r$, and take $M_0\ge\ell+2$. Let $\varepsilon_1=0$ and $\varepsilon_2,\dots,\varepsilon_{M_0}\in\{0,1\}$. Compute $S_k$ for $k\le M_0+\ell+1$ (these use only $\varepsilon_n$ with $n\le M_0$) and $c_k=\lfloor W^{(\ell+1)}_k/2^{\ell+1}\rfloor$. Suppose that \eqref{eq:E} holds for $2\le k\le M_0$ and $c_2=0$. Then $\varepsilon$ extends uniquely to a representation of $1/2$ at order $r$, by the rule $\varepsilon_k=1-((S_k+c_{k+1})\bmod2)$ for $k>M_0$. Conversely, the prefix of every representation passes this check.
\end{theorem}
\begin{proof}
For $k>M_0$ the window defining $c_{k+1}$ uses $S_q$ with $q\le k+\ell+1<2k$, hence only digits $\varepsilon_n$ with $n<k$, so the rule is well defined. By the definition of $\ell_r$ (and directly from Lemma~\ref{lem:pin} when $r=2$, where $C_2=0$), no window of length $\ell+1$ is $C$-saturated. By Lemmas~\ref{lem:floor} and~\ref{lem:pin}, every computed $c_k$ therefore equals $\lfloor X_k\rfloor$ for the final sequence, and satisfies $c_k=\lfloor(S_k+c_{k+1})/2\rfloor$. With $\varepsilon_k$ defined by parity, this gives \eqref{eq:E} for $k>M_0$. The check gives \eqref{eq:E} for $k\le M_0$ and $c_2=0$, so Lemma~\ref{lem:carry} applies. The support is infinite, since otherwise $S_m=c_m=0$ for large $m$ and \eqref{eq:E} would force $\varepsilon_m=1$. The converse follows from Lemmas~\ref{lem:carry} and~\ref{lem:floor}.
\end{proof}

\begin{remark}
The binary digits of $1/2=0.0111\ldots_2$ are all $1$, so the parity rule can never produce an illegal digit. The only thing that can fail is a short prefix. This is special to the target $1/2$. By uniqueness (Lemma~\ref{lem:unique}), the only prefix worth testing is the greedy one.
\end{remark}

\section{Resets and quasi-polynomial windows}\label{sec:reset}\label{sec:quasi}

\subsection{Support-independent reset positions}

The pinning length is controlled by positions at which every admissible carry must vanish.  Define
\[
U_r(m)=\sum_{t\ge0}\frac{d_r(m+t)}{2^{t+1}}
      =\sum_{j=2}^{r}\frac{2^{-(a_j(m)+1)}}{1-2^{-j}},
\qquad a_j(m)=(-m)\bmod j.
\]
For every digit sequence, the carry from Lemma~\ref{lem:floor} satisfies
$c_m\le\lfloor U_r(m)\rfloor$.  We call $m$ a \emph{reset position} if $U_r(m)<1$, and write
$G(r)$ for the largest gap between consecutive reset positions (periodically modulo $L_r$).

The elementary periodic reset is already enough to show that $G(r)$ is finite.

\begin{lemma}[Periodic reset]\label{lem:reset}
If $m\equiv1\pmod{L_r}$, then
\[
U_r(m)=\sum_{j=2}^r\frac1{2^j-1}<0.61,
\]
so every admissible carry has $c_m=0$.  In particular $G(r)\le L_r$.
\end{lemma}
\begin{proof}
For $j\mid L_r$ we have $a_j(m)=j-1$.  The displayed sum is bounded by
$\sum_{j\ge2}(2^j-1)^{-1}=E-1<0.61$.
\end{proof}

This gives only the natural exponential scale $L_r=\exp((1+o(1))r)$.  We now construct reset positions much more frequently, which at the same time breaks every saturated window of comparable length.

\subsection{Killer positions and the quasi-polynomial bound}

Lemma~\ref{lem:chain} gives only $\ell_r<L_r+r$, while Lemma~\ref{lem:reset} gives only $G(r)\le L_r$. Both quantities are controlled by one family of positions. Fix $r\ge2$ and put
\[
\tau=\lceil\log_2r\rceil+3,\qquad\kappa=\tau+1,\qquad\sigma=2\kappa,\qquad\Lambda_r=\prod_{p\le\sigma}p^{\lfloor\log_pr\rfloor},
\]
and let $\mathcal P_r$ be the set of primes in $(\sigma,r]$ (possibly empty). Thus $\Lambda_r$ is the $\sigma$-smooth part of $L_r$, and $L_r=\Lambda_r\prod_{p\in\mathcal P_r}p^{\lfloor\log_pr\rfloor}$.

\begin{lemma}[Killer positions]\label{lem:killer}
Let $i\equiv1\pmod{\Lambda_r}$, and suppose that no prime of $\mathcal P_r$ divides any of $i,i+1,\dots,i+\tau$. Then:
\begin{enumerate}\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $d_r(i+a)\le d(1+a)-1$ for $0\le a\le\tau$, with equality when $1+a\le r$; in particular $d_r(i)=0$;
\item $i$ is a reset position: $U_r(i)<1$;
\item no window $[k,e]$ with $k\le i\le e-\tau$ is $C_r$-saturated for the caps $d_r$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $2\le j\le r$ divide $i+a$. No prime factor of $j$ lies in $\mathcal P_r$, and all are at most $r$, so they are at most $\sigma$; each prime power in $j$ is at most $r$, so $j\mid\Lambda_r$. Since $i+a\equiv1+a\pmod j$, we get $j\mid1+a$. Conversely, a divisor $j\in[2,r]$ of $1+a$ satisfies $j\le\kappa<\sigma$, so $j\mid\Lambda_r$ and $j\mid i+a$. Hence $d_r(i+a)$ counts the divisors of $1+a$ in $[2,r]$.

(ii) Since $d_r\le r-1$ and $2^\tau\ge8r$,
\[
U_r(i)=\sum_{t\ge0}\frac{d_r(i+t)}{2^{t+1}}\le\sum_{n=1}^{\tau}\frac{d(n)-1}{2^n}+\frac{r-1}{2^\tau}<(E-1)+\frac18<1,
\]
because $\sum_{n\ge1}(d(n)-1)2^{-n}=\sum_{k\ge1}(2^k-1)^{-1}-1=E-1=0.6066\ldots$.

(iii) Suppose $[k,e]$ is saturated with $k\le i\le e-\tau$, and let $g$ be the recursion of Lemma~\ref{lem:sat} with $g_{e+1}=C_r$. All $g_m\le r-1$ (proof of Lemma~\ref{lem:chain}), and $g_m\le(d_r(m)+g_{m+1})/2$. Iterating $\tau$ times from $m=i+1$, which is possible since $i+1+\tau\le e+1$,
\[
g_{i+1}\le\sum_{t=0}^{\tau-1}\frac{d_r(i+1+t)}{2^{t+1}}+\frac{r-1}{2^\tau}\le\sum_{n\ge2}\frac{d(n)-1}{2^{n-1}}+\frac18=2(E-1)+\frac18<2.
\]
So $g_{i+1}\le1$, and $g_i=\lfloor(d_r(i)+g_{i+1})/2\rfloor=\lfloor g_{i+1}/2\rfloor=0$, a contradiction.
\end{proof}

The positions of Lemma~\ref{lem:killer} are those $i=1+\Lambda_rx$ for which $x$ avoids, modulo each $p\in\mathcal P_r$, the $\kappa$ classes $-(1+a)\Lambda_r^{-1}$ with $0\le a\le\tau$. These classes are distinct, because $1\le1+a\le\kappa<p$. The gaps of such a set are bounded by an elementary sieve.

\begin{proposition}[A Bonferroni sieve]\label{prop:bonferroni}
Let $\kappa\ge1$, let $\mathcal P$ be a finite set of primes $p>2\kappa$, and for each $p\in\mathcal P$ let $F_p\subseteq\mathbb Z/p\mathbb Z$ have $\kappa$ elements. Put $\lambda=\sum_{p\in\mathcal P}\kappa/p$ and let $m$ be an odd integer with $m+1\ge\max(e^2\lambda,\lambda+\kappa+1)$. Then every interval of $h\ge2(1+\kappa|\mathcal P|)^me^{\lambda+\kappa}$ consecutive integers contains an $x$ with $x\bmod p\notin F_p$ for all $p\in\mathcal P$.
\end{proposition}
\begin{proof}
Let $I$ be such an interval and $N$ the number of admissible $x\in I$. For $S\subseteq\mathcal P$ let $N_S$ be the number of $x\in I$ with $x\bmod p\in F_p$ for all $p\in S$. By the Chinese remainder theorem this condition defines $\kappa^{|S|}$ classes modulo $d_S=\prod_{p\in S}p$, each meeting $I$ in $h/d_S+\theta$ elements with $|\theta|<1$. By the Bonferroni inequalities, since $m$ is odd,
\[
N\ge\sum_{|S|\le m}(-1)^{|S|}N_S\ge h\sum_{j=0}^m(-1)^je_j-\sum_{j=0}^m\binom{|\mathcal P|}{j}\kappa^j,
\]
where $e_j$ is the $j$th elementary symmetric function of the numbers $y_p=\kappa/p$. Applying the Bonferroni inequalities to independent events of probabilities $y_p$ gives $\sum_{j\le m}(-1)^je_j\ge V-e_{m+1}$, where $V=\prod_{p\in\mathcal P}(1-y_p)$. Now $e_{m+1}\le\lambda^{m+1}/(m+1)!\le(e\lambda/(m+1))^{m+1}\le e^{-(m+1)}\le e^{-\lambda-\kappa-1}$. Since $0<y_p<1/2$ and $\log(1-y)\ge-y-y^2$ on $[0,1/2]$, and $\sum_{p>2\kappa}p^{-2}<1/(2\kappa)$, we have $V\ge e^{-\lambda-\kappa/2}\ge e^{-\lambda-\kappa}$, so $V-e_{m+1}>V/2\ge e^{-\lambda-\kappa}/2$. Finally $\sum_{j\le m}\binom{|\mathcal P|}j\kappa^j\le(1+\kappa|\mathcal P|)^m$. Hence $N>he^{-\lambda-\kappa}/2-(1+\kappa|\mathcal P|)^m\ge0$.
\end{proof}

For $\kappa=1$ this is the classical Jacobsthal setting \cite{Iwaniec,CostelloWatts,HajduSaradha}; here $\kappa\asymp\log r$ grows, and the proposition is included only to keep that dependence explicit.

\begin{theorem}[Quasi-polynomial windows and resets]\label{thm:quasi}
For $r\ge2$ let $\lambda=\sum_{p\in\mathcal P_r}\kappa/p$, let $m$ be the least odd integer with $m+1\ge\max(e^2\lambda,\lambda+\kappa+1)$, and put
\[
H_r=\bigl\lceil2(1+\kappa\,\pi(r))^me^{\lambda+\kappa}\bigr\rceil,\qquad G_*(r)=\Lambda_r(H_r+1).
\]
Every interval of $G_*(r)$ consecutive integers contains a position satisfying the hypotheses of Lemma~\ref{lem:killer}. Consequently
\[
\ell_r\le G_*(r)+\tau\qquad\text{and}\qquad G(r)\le G_*(r),
\]
and $\log G_*(r)=O\bigl((\log r)^2\log\log r\bigr)$.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:bonferroni}, with $\mathcal P=\mathcal P_r$ and the classes described before it, every $H_r$ consecutive integer values of $x$ contain an admissible one, since $|\mathcal P_r|\le\pi(r)$. An interval of $\Lambda_r(H_r+1)$ consecutive integers contains the numbers $1+\Lambda_rx$ for at least $H_r$ consecutive $x$, hence a position of Lemma~\ref{lem:killer}. Such positions are resets by Lemma~\ref{lem:killer}(ii), which gives the bound for $G(r)$. If $[k,e]$ is a window of length at least $G_*(r)+\tau$, then $[k,e-\tau]$ contains such a position, and by Lemma~\ref{lem:killer}(iii) the window is not saturated; this gives the bound for $\ell_r$.

For the growth, $\kappa\le\log_2r+5$, and the prime number theorem with Mertens' estimate \cite{RS} gives $\lambda\le\kappa(\log\log r+2)$ and $\log(1+\kappa\pi(r))\le2\log r$ for $r\ge16$. Hence $m\le e^2\lambda+\kappa+3=O(\log r\log\log r)$, and $\log\Lambda_r\le\pi(\sigma)\log r=O((\log r)^2)$. Writing $x=(1+\kappa\pi(r))^me^{\lambda+\kappa}$, we have $x\ge e^{\kappa}\ge2$, so $H_r+1\le2x+2\le3x$. Therefore $\log G_*(r)\le\log\Lambda_r+\log3+2m\log r+\lambda+\kappa=O((\log r)^2\log\log r)$.
\end{proof}

The bound is far from the data and is not useful for the scanned orders in Table~\ref{tab:pin}.  It is an asymptotic structural result.  Numerically $\log G_*(r)$ is about $7(\log r)^2\log\log r$: it is $644$ at $r=10^3$ and $3375$ at $r=10^6$, against $\log L_r\approx r$.  Because the auxiliary odd integer $m$ changes discretely, the comparison with $L_r$ oscillates at moderate $r$; for example the explicit bound is smaller at $r=500$ but larger at $r=520$.  In a direct evaluation it is below $L_r$ throughout $600\le r\le10^6$, and asymptotically it wins by an exponential factor.  The computed values in Table~\ref{tab:pin} satisfy $\ell_r<68r$ for $r\le30$, but $\ell_r/r$ is not stable in this range, so the data do not indicate the true growth rate.  Whether $\ell_r$ admits a polynomial bound is open.

\begin{corollary}[Certificates of quasi-polynomial length]\label{cor:quasi}
For every $r\ge2$, representability of $1/2$ at order $r$ is decided by the unique greedy
prefix of length
\[
r^{O(\log r\,\log\log r)}
 =\exp\!\bigl(O((\log r)^2\log\log r)\bigr).
\]
More precisely, Theorem~\ref{thm:pin} may be applied with
$\ell=G_*(r)+\tau$.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{thm:pin} uses $\ell_r$ only through the fact that no window of
length $\ell+1$ is saturated.  Theorem~\ref{thm:quasi} gives this for
$\ell=G_*(r)+\tau$.  By uniqueness, the only prefix that can pass the test is the greedy one.
\end{proof}

Lemma~\ref{lem:reset} and Cook's finite-decision framework \cite{CookSurface} work on the scale $L_r=\exp((1+o(1))r)$, which Theorem~\ref{thm:quasi} replaces by a quasi-polynomial one.  At finite $r$ the small-prime structure is absorbed into $\Lambda_r$; in the full series no finite modulus absorbs all divisor channels, which is the source of the obstruction in Proposition~\ref{prop:barrier}.

\subsection{Propagation between resets}\label{subsec:prop}

Reset positions also give a second finite reduction, which uses no saturated windows and depends
only on the reset gap $G(r)$.  Between two consecutive resets that are close enough, every carry
is determined by digits that are already known, and the parity rule fills in the block.

\begin{theorem}[Reset propagation]\label{thm:prop}
Fix $r\ge2$, and let $P>G(r)$ be a reset position.  Let $\varepsilon_1=0$ and
$\varepsilon_2,\dots,\varepsilon_{P-1}\in\{0,1\}$, put $c_P=0$, and define
$c_k=\lfloor(S_k+c_{k+1})/2\rfloor$ for $k=P-1,P-2,\dots,2$; these $S_k$ use only $\varepsilon_n$
with $n<P$.  Suppose that \eqref{eq:E} holds for $2\le k\le P-1$ and that $c_2=0$.  Then
$\varepsilon$ extends uniquely to a representation of $1/2$ at order $r$.  Explicitly, if $p<q$
are consecutive reset positions with $p\ge P$, then $q<2p$, every $S_k$ with $p\le k<q$ uses only
$\varepsilon_n$ with $n<p$, and for $k=q-1,q-2,\dots,p$
\[
c_q=0,\qquad c_k=\Bigl\lfloor\frac{S_k+c_{k+1}}2\Bigr\rfloor,\qquad
\varepsilon_k=1-\bigl((S_k+c_{k+1})\bmod2\bigr).
\]
Conversely, the prefix of every representation passes this check.
\end{theorem}

\begin{proof}
Consecutive resets $p<q$ with $p\ge P$ satisfy $q-p\le G(r)<P\le p$, so $q\le2p-1$.  For
$p\le k<q$ the number $S_k$ involves only $\varepsilon_{k/j}$ with $j\ge2$, and
$k/j\le(q-1)/2<p$.  Hence, proceeding block by block from $P$, the displayed rules define
$\varepsilon_k$ and $c_k$ for every $k\ge P$.  Inside each block \eqref{eq:E} holds: writing
$S_k+c_{k+1}=2c_k+s$ with $s\in\{0,1\}$, we have $\varepsilon_k=1-s$ and
$\varepsilon_k+S_k+c_{k+1}=1+2c_k$.

The blocks fit together.  In the block that starts at a reset $q$ and ends before the next reset
$q'$, the backward recursion gives
$c_q\le\bigl\lfloor\sum_{0\le t<q'-q}S_{q+t}2^{-(t+1)}\bigr\rfloor\le\lfloor U_r(q)\rfloor=0$,
because $S\le d_r$.  So the value $c_q=0$ used at the right end of the preceding block, or of
the prefix when $q=P$, is the value computed in the block starting at $q$.  Thus \eqref{eq:E}
holds for every $k\ge2$, with $c_2=0$, and the same estimate gives $0\le c_k\le C_r$
throughout.  Lemma~\ref{lem:carry} shows that $\varepsilon$ represents $1/2$, and
Lemma~\ref{lem:unique} gives uniqueness.

Conversely, for a representation the carries are $c_k=\lfloor X_k\rfloor$ by
Lemma~\ref{lem:floor}.  They vanish at reset positions, because $X_k\le U_r(k)$, and they satisfy
$c_k=\lfloor(S_k+c_{k+1})/2\rfloor$.  So the carries computed in the check are the true ones, and
\eqref{eq:E} holds on the prefix.
\end{proof}

Let $P_r$ be the least reset position greater than $G(r)$.  The interval $(G(r),2G(r)]$ contains
a reset, so $P_r\le2G(r)$.  By uniqueness, representability of $1/2$ at order $r$ is decided by
the greedy prefix of length $P_r-1$.  Since the positions of Lemma~\ref{lem:killer} are resets
by part~(ii), Theorem~\ref{thm:quasi} gives $G(r)\le G_*(r)$, so Theorem~\ref{thm:prop} recovers
Corollary~\ref{cor:quasi} using only parts~(i) and~(ii) of Lemma~\ref{lem:killer}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{\qquad}rrrr@{}}
\toprule
$r$ & $G(r)$ & $P_r$ & $\ell_r$ & $r$ & $G(r)$ & $P_r$ & $\ell_r$ & $r$ & $G(r)$ & $P_r$ & $\ell_r$\\
\midrule
2 & 1 & 2 & 0 & 9 & 48 & 61 & 49 & 16 & 216 & 331 & 219\\
3 & 2 & 3 & 3 & 10 & 60 & 61 & 61 & 17 & 372 & 397 & 376\\
4 & 4 & 5 & 5 & 11 & 84 & 157 & 88 & 18 & 372 & 397 & 377\\
5 & 12 & 13 & 15 & 12 & 84 & 157 & 88 & 19 & 564 & 577 & 570\\
6 & 18 & 31 & 19 & 13 & 138 & 157 & 144 & 20 & 612 & 841 & 617\\
7 & 24 & 31 & 27 & 14 & 144 & 157 & 149 & 21 & 660 & 841 & 666\\
8 & 36 & 37 & 39 & 15 & 216 & 331 & 219 & 22 & 726 & 841 & 730\\
\bottomrule
\end{tabular}
\caption{Reset gap $G(r)$, propagation checkpoint $P_r$ and pinning length $\ell_r$
(Table~\ref{tab:pin}).  For every $r$ in this range the greedy prefix passes the check of
Theorem~\ref{thm:prop}, which therefore re-proves the rows $2\le r\le22$ of
Table~\ref{tab:pin} by a different method.}\label{tab:prop}
\end{table}

We computed the reset positions modulo $L_r$ for $2\le r\le22$ in exact integer arithmetic, using
the first $56$ terms of $U_r$ and the bound $(r-1)2^{-56}$ for the tail; no residue was undecided
(\texttt{reset.c}).  The prefix check of Theorem~\ref{thm:prop} passes for every $r$ in this
range, and the propagated digits agree with the exact greedy expansion as far as it was
computed, at least $P_r+3G(r)$ (\texttt{propcheck.py}).  In this range $G(r)<\ell_r\le G(r)+6$
for $3\le r\le22$, so the two reductions need prefixes of comparable length; this is an
observation, not a theorem.  The advantage of propagation is that its scan evaluates only the
explicit periodic function $U_r$, and its proof needs no analysis of saturated windows.  For
$5\le r\le22$ every reset position $m$ also has $d_r(m)=0$.

\section{Certificates}\label{sec:cert}

\subsection{\texorpdfstring{Pinning certificates for $r\le30$}{Pinning certificates for r <= 30}}
The orders $3\le r\le22$ were also certified by Cook with his decision procedure \cite{CookSurface}; the certificates below are independent of his. For each $r$ we computed $C_r$ exactly by running the recursion $c_k=\lfloor(d_r(k)+c_{k+1})/2\rfloor$ twice around the period from the starting values $0$ and $r-1$, which agree on the second pass. We computed $\ell_r$ with the recursion of Lemma~\ref{lem:sat} over all right ends modulo $L_r$. We then took the greedy prefix in exact rational arithmetic up to $M_0=\max(200,\ell_r+60)$ and checked the conditions of Theorem~\ref{thm:pin} in integer arithmetic, including that every window used is pinned. All checks passed (Table~\ref{tab:pin}). For $r\ge19$ the period $L_r$ exceeds $2\cdot10^8$, so the exhaustive scans were implemented in C; source and machine-readable outputs are included in the ancillary archive.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrr@{\qquad}rrrrr@{}}
\toprule
$r$ & $L_r$ & $C_r$ & $\ell_r$ & $M_0$ & $r$ & $L_r$ & $C_r$ & $\ell_r$ & $M_0$\\
\midrule
2 & 2 & 0 & 0 & 200 & 16 & 720{,}720 & 7 & 219 & 279\\
3 & 6 & 1 & 3 & 200 & 17 & 12{,}252{,}240 & 8 & 376 & 436\\
4 & 12 & 1 & 5 & 200 & 18 & 12{,}252{,}240 & 8 & 377 & 437\\
5 & 60 & 2 & 15 & 200 & 19 & 232{,}792{,}560 & 9 & 570 & 630\\
6 & 60 & 2 & 19 & 200 & 20 & 232{,}792{,}560 & 9 & 617 & 677\\
7 & 420 & 3 & 27 & 200 & 21 & 232{,}792{,}560 & 10 & 666 & 726\\
8 & 840 & 3 & 39 & 200 & 22 & 232{,}792{,}560 & 10 & 730 & 790\\
9 & 2{,}520 & 4 & 49 & 200 & 23 & 5{,}354{,}228{,}880 & 11 & 1023 & 1083\\
10 & 2{,}520 & 4 & 61 & 200 & 24 & 5{,}354{,}228{,}880 & 11 & 1023 & 1083\\
11 & 27{,}720 & 5 & 88 & 200 & 25 & 26{,}771{,}144{,}400 & 12 & 1265 & 1325\\
12 & 27{,}720 & 5 & 88 & 200 & 26 & 26{,}771{,}144{,}400 & 12 & 1443 & 1503\\
13 & 360{,}360 & 6 & 144 & 204 & 27 & 80{,}313{,}433{,}200 & 13 & 1504 & 1564\\
14 & 360{,}360 & 6 & 149 & 209 & 28 & 80{,}313{,}433{,}200 & 13 & 1504 & 1564\\
15 & 360{,}360 & 7 & 219 & 279 & 29 & 2{,}329{,}089{,}562{,}800 & 14 & 1949 & 2009\\
 & & & & & 30 & 2{,}329{,}089{,}562{,}800 & 14 & 1949 & 2009\\
\bottomrule
\end{tabular}
\caption{Pinning certificates. By Theorem~\ref{thm:pin}, each row proves that $1/2$ is representable at order $r$.}\label{tab:pin}
\end{table}

For $r=23$ and $24$ the value $\ell_r=1023=2^{10}-1$ is a coincidence of the data, not a limit of the code, which has no cap on run length. The explicit window of length $1023$ ending at $871{,}374{,}004$ is saturated for both orders, as we checked directly in integer arithmetic, and the run cannot be extended; this proves $\ell_r\ge1023$. The upper bound needs the complete scan over all $5{,}354{,}228{,}880$ right ends. For this we used a dynamic program over positions (\texttt{pin\_dp.c}), independent of the direct per-right-end scan (\texttt{pin\_big.c}), that computes the caps from a table of period $L_{22}$, so that it needs $233$\,MB instead of $5.4$\,GB. It reproduces the complete run-length histograms of the direct scan at $r=17,19,21,22$. For $r=23$ and $24$ it gives $\ell_r=1023$, attained at six right ends, the first being $871{,}374{,}004$, in about two minutes per order on one core; the histograms and their hashes are ancillary files. In every case $C_r=\lfloor(r-1)/2\rfloor$, as Lemma~\ref{lem:Cr} shows in general. The window length $\ell_r$ grows much more slowly than $L_r$: Theorem~\ref{thm:quasi} gives $\ell_r=\exp(O((\log r)^2\log\log r))$, and the computed values are far below this.  The ratio $\ell_r/r$ rises from about $33$ at $r=22$ to about $67$ at $r=29$ and $65$ at $r=30$, so the data do not settle whether $\ell_r$ grows linearly.

\subsection{Reproducibility of the large scans}
For $r\ge23$ the periods ($L_{23}=L_{24}=5{,}354{,}228{,}880$, $L_{25}=L_{26}=26{,}771{,}144{,}400$, $L_{27}=L_{28}=80{,}313{,}433{,}200$, $L_{29}=L_{30}=2{,}329{,}089{,}562{,}800$) are too long to store, so the scan program \texttt{pin\_dp.c} keeps a cap table of period $L_{22}=232{,}792{,}560$ and adds the divisibility indicators for $j>22$ on the fly; a circular pre-pass of $4096$ positions detects any run crossing the period boundary, and none occurs.  For $r\ge27$ we used the block-parallel form \texttt{pin\_par.c}, in which each block of $2^{26}$ positions is preceded by a pre-pass of $8192$ positions started from a sentinel, so that every run crossing a block boundary is computed exactly or flagged; none was flagged.  Both programs reproduce the complete run-length histograms of the direct scan at $r=19$ and $22$ (and \texttt{pin\_dp.c} also at $r=17,21$).  Each histogram contains exactly $L_r$ right endpoints.  The maximizers are six for $r=23,24$, one for $r=25$ (at $25{,}893{,}176{,}406$) and $r=26$ (at $23{,}633{,}763{,}124$), two for $r=27$ (the first at $51{,}255{,}731{,}345$), five for $r=28$ (the first at $23{,}504{,}407{,}745$), two for $r=29$ (the first at $138{,}508{,}492{,}086$), and two for $r=30$, the first again at $138{,}508{,}492{,}086$.  Since $L_{30}=L_{29}$ and $d_{30}\ge d_{29}$ pointwise with $C_{30}=C_{29}$, every saturated window at order $29$ remains saturated at order $30$, so $\ell_{30}\ge\ell_{29}$; the scan shows equality.  The orders $28$, $29$ and $30$ were scanned with $10$ threads on an Apple M4 laptop, in $4$ minutes, $2$ hours $51$ minutes and $4$ hours $17$ minutes respectively, and each maximal window was recomputed by an independent direct recursion.  For every $r\le22$ the two dynamic programs give identical histograms, which also agree with the direct per-right-end scan for $r\le19$ and $r=21,22$.  The prefix checks of Theorem~\ref{thm:pin} pass with $M_0=\ell_r+60$.  Sources, full histograms, machine descriptions and SHA-256 digests are in the ancillary archive.

Two kinds of evidence support Table~\ref{tab:pin}, and they differ in strength.  For $r\le22$ the complete histograms were computed by several programs, including the direct per-right-end scan, and were reproduced byte for byte by an independently written scan, so these values of $\ell_r$ rest on independent full scans.  For $23\le r\le30$ the archive records one complete scan for each order: \texttt{pin\_dp.c} for $23\le r\le26$ and \texttt{pin\_par.c} for $27\le r\le30$, both validated against the direct scan as described above.  For each of these orders the lower bound on $\ell_r$ is confirmed independently, since a direct recursion recomputes a maximal window, and each histogram sums to exactly $L_r$.  These checks do not exclude a longer window.  So for $23\le r\le30$ the upper bound on $\ell_r$, and with it the corresponding rows of Table~\ref{tab:pin}, rests on a single complete scan.  Independent re-runs are welcome; the archive contains the sources, commands and digests needed.

\section{The full series: an explicit candidate}\label{sec:open}

\subsection{\texorpdfstring{The $C_2$ process}{The C2 process}}
The constructions above make sense at $r=\infty$. Put $S_m=\sum_{j\ge2,\,j\mid m}\varepsilon_{m/j}$, so that $S_m\le d(m)-2$ when $\varepsilon_1=0$, and let $\overline{C}(k)\ge\lfloor\overline{X}_k\rfloor$ be a carry bound computed with caps $d(m)-2$. Since $d(m)<2\sqrt m$, one may take $\overline{C}(k)=\lfloor2\sqrt k\rfloor+1$, because $\overline{X}_k<\sum_{i\ge0}2\sqrt{k+i}\,2^{-(i+1)}\le2\sqrt k+1/\sqrt k$. Lemmas~\ref{lem:carry}, \ref{lem:floor} and~\ref{lem:pin} hold verbatim, with $C_r$ replaced by $\overline{C}(k+\ell)$ for a window starting at $k$. The \emph{$C_2$ process} for $1/2$ takes the greedy prefix $\varepsilon_1,\dots,\varepsilon_{M_0}$ and then, for $k>M_0$, reads $S_{k+1},S_{k+2},\dots$ until the window is pinned, sets $c_{k+1}$ to the pinned value, and puts $\varepsilon_k=1-((S_k+c_{k+1})\bmod2)$. It \emph{stalls} at $k$ if no window inside $[k+1,2k-1]$ is pinned, since beyond $2k-1$ the values $S_q$ depend on undetermined digits.

\begin{theorem}[$C_2$ criterion]\label{thm:c2}
If the $C_2$ process never stalls, and the prefix satisfies \eqref{eq:E} with $c_2=0$, then the set $A=\{n:\varepsilon_n=1\}$ is infinite and
\[
\sum_{n\in A}\frac1{2^n-1}=\frac12 .
\]
\end{theorem}
\begin{proof}
As in Theorem~\ref{thm:pin}, every pinned value equals $\lfloor X_k\rfloor$ for the final sequence, so \eqref{eq:E} holds for all $k\ge2$ with $c_2=0$. The carries are $O(\sqrt{k})$, so $c_{M+1}2^{-M}\to0$ and the telescoping in Lemma~\ref{lem:carry} goes through. Infinite support follows as before.
\end{proof}

The proof also gives a quantitative statement for a finite run. If the process has not stalled up to $N$, then \eqref{eq:E} holds for $2\le k\le N$ with carries that are pinned for every completion of $\varepsilon_1,\dots,\varepsilon_N$. Telescoping gives $\sum_{m=2}^N(\varepsilon_m+S_m)2^{-m}=\tfrac12-2^{-N}-c_{N+1}2^{-N}$, while the tail equals $2^{-N}\bigl(X_{N+1}+\sum_{i\ge0}\varepsilon_{N+1+i}2^{-(i+1)}\bigr)$. Hence:

\begin{corollary}\label{cor:approx}
If the $C_2$ process does not stall up to $N$, then $\bigl|\sum_{n\in A'}\frac1{2^n-1}-\frac12\bigr|\le2^{-N}$ for every $A'$ that agrees with $A$ on $[1,N]$. In particular $\operatorname{dist}(1/2,C_2)\le2^{-N}$.
\end{corollary}

The process begins
\[
A=\{2,3,6,7,14,20,21,26,27,32,33,34,35,38,39,42,44,45,46,47,48,49,50,51,53,55,\dots\},
\]
which is the greedy expansion of $1/2$ in the weights $1/(2^n-1)$. We ran it to $N=10^8$ in exact integer arithmetic, with $\overline{C}(k)$ computed by the backward recursion $\lfloor(d(k)-2+\overline{C}(k+1))/2\rfloor$ started from $3\cdot10^4>2\sqrt{2N}+1$. By the bound above and monotonicity of the recursion, every $\overline{C}(k)$ used is a rigorous upper bound for the true carry. It never stalled. The longest window needed had length $31$ (first at $k=43{,}177{,}919$), \eqref{eq:E} holds on $[2,N]$ with pinned carries, and $c_2=0$. The largest carry was $196$, and the density of $A$ on $(N/2,N]$ is $0.50005$. By Corollary~\ref{cor:approx},
\[
\Bigl|\sum_{n\in A'}\frac1{2^n-1}-\frac12\Bigr|\le2^{-10^8}
\]
for every $A'$ that agrees with $A$ on $[1,10^8]$.

The window lengths have a geometric tail (Table~\ref{tab:tail}).  For calibration, if the unresolved residue of a window of length $L-1$ were uniform, it would stay unpinned with probability about $\overline C_N/2^{L-1}$, where $\overline C_N=16.0806$ is the mean of the carry bound $\overline C(k)$ over $M_0<k\le N=10^8$ (with $M_0=64$); this gives the benchmark $B_L=(N-M_0)\overline C_N/2^{L-1}$.  It is a descriptive calibration only, since the windows overlap and the caps create residue-class effects; Section~\ref{sec:typical} explains the tail rigorously.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$L$ & $14$ & $18$ & $20$ & $22$ & $24$ & $26$ & $28$\\
\midrule
depths with window $\ge L$ & $195{,}868$ & $12{,}453$ & $3140$ & $813$ & $198$ & $37$ & $7$\\
uniform-residue benchmark & $196{,}297$ & $12{,}269$ & $3067$ & $767$ & $192$ & $48$ & $12$\\
\bottomrule
\end{tabular}
\caption{Tail of the window lengths in the $C_2$ process through $10^8$.  The benchmark is
a calibration only, not a stochastic model for the deterministic sequence.}\label{tab:tail}
\end{table}

As checks, exact partial sums at $M=10^3,5\cdot10^3,2\cdot10^4$ have errors of order $2^{-M}$, as Corollary~\ref{cor:approx} requires, and an independent implementation reaches $10^8$ with the same record event, maximal carry and density.

\begin{conjecture}\label{conj}
The $C_2$ process for $1/2$ never stalls. Consequently $\sum_{n\in A}1/(2^n-1)=1/2$ for the explicit set $A$ above, and Erd\H{o}s Problem~257 has a negative answer.
\end{conjecture}

A stall at $k$ requires the whole window $S_{k+1},\dots,S_{2k-1}$ to be saturated, a run of length about $k$ in which the recursion of Lemma~\ref{lem:sat} never reaches $0$.  Section~\ref{sec:typical} shows that this happens only if the support is constant on most of $(k,2k)$, and Section~\ref{sec:barriers} shows why bounds on divisor counts alone cannot exclude it.

\subsection{Relation to the finite orders}
Below $2r$ the order-$r$ divisor-channel sums agree with the full sums, because a missing
multiplier $j>r$ would force $q/j<2$ and $\varepsilon_1=0$.  More generally, the order-$r$
representing sets converge coordinatewise to the full greedy candidate $A$: for each fixed digit,
the truncated weights converge monotonically to the reciprocal-Mersenne weights, and the full
greedy step cannot meet a tie because such a tie would make $1/2$ a finite reciprocal-Mersenne
subsum, whose reduced denominator is odd.  Thus any compactness limit from
Theorem~\ref{thm:compact} is this same candidate.  The finite-order route therefore does not bypass
the full problem; rather, it gives exact finite approximations to the same object.  Certificates for
an unbounded set of orders would prove Conjecture~\ref{conj}.  A stall of the full process, however,
would only stop this certification mechanism and would not prove $1/2\notin C_2$.

The finite orders can also be read as the full problem at nearby targets.

\begin{proposition}[Finite orders as shifted targets]\label{prop:shift}
Let $r\ge2$ and $A\subseteq\mathbb N$.  Then $\sum_{n\in A}w^{(r)}_n=\frac12$ if and only if
\[
\sum_{n\in A}\frac1{2^n-1}=\frac12+\eta_r(A),\qquad \eta_r(A)=\sum_{n\in A}\frac{2^{-rn}}{2^n-1}.
\]
If $2,3\in A$, then $\eta_r(A)=\tfrac13\,4^{-r}\bigl(1+O(2^{-r})\bigr)$.
\end{proposition}
\begin{proof}
The first statement is $w^{(r)}_n=(1-2^{-rn})/(2^n-1)$.  For the second, the term $n=2$ is $\tfrac13 4^{-r}$, and the remaining terms total at most $\sum_{n\ge3}2^{-rn}\le2\cdot8^{-r}$.
\end{proof}

Every computed $A_r$ contains $2$ and $3$.  Numerically $3\cdot4^r\eta_r(A_r)$ equals $1.0017$, $1.0004$, $1.0001$ and $1.00003$ at $r=8,10,12,14$.  The first disagreement between $A_r$ and $A_*$ occurs at $n=18,22,25,30,31,37,41$ for $r=8,10,\dots,20$, that is, at depth about $2r$, where a perturbation of size $4^{-r}$ first becomes visible.  After it the two supports agree on only $46$--$54\%$ of the digits up to $260$, as unrelated sequences would.  Certificates for infinitely many $r$ therefore give points $\frac12+\eta_r$ of $C_2$ converging to $\frac12$, which is Theorem~\ref{thm:compact} again.  The converse is not clear: $\frac12\in C_2$ does not obviously force the shifted points into $C_2$.  The finite-order programme may therefore be strictly harder than Conjecture~\ref{conj}.

Theorem~\ref{thm:quasi} settles the uniform \emph{window-size} part of the finite-order problem at
quasi-polynomial scale.  What remains is to prove that the greedy prefix passes the resulting finite
check for unboundedly many orders.  Whether $\ell_r$ itself admits a polynomial bound is also open.

\section{Other rational targets}\label{sec:targets}

\subsection{The carry formulation}
Let $\mu$ be the M\"obius function and $*$ Dirichlet convolution. For $A\subseteq\mathbb N$ put $f_A(m)=\#\{a\in A:a\mid m\}$, so that $f_A=\mathbf 1_A*\mathbf 1$ and $\sum_{n\in A}1/(2^n-1)=\sum_{m\ge1}f_A(m)2^{-m}$. A function $f:\mathbb N\to\mathbb Z$ equals some $f_A$ if and only if $\mu*f$ takes only the values $0$ and $1$, and then $\mathbf 1_A=\mu*f$.

\begin{proposition}[Carry formulation]\label{prop:mobius}
Let $0<t<E$ and write $t=\lfloor t\rfloor+\sum_{m\ge1}b_m2^{-m}$ with $b_m\in\{0,1\}$ (either expansion if $t$ is dyadic). For an integer sequence $c=(c_m)_{m\ge1}$ put $f_c(m)=b_m+2c_m-c_{m+1}$. Then $t=\sum_{n\in A}1/(2^n-1)$ for some infinite $A$ if and only if there is a sequence $c$ with
\[
c_1=\lfloor t\rfloor,\qquad c_m\ge0,\qquad c_m2^{-m}\to0,\qquad \mu*f_c\in\{0,1\}^{\mathbb N}\ \text{with infinite support}.
\]
In that case $A=\{n:(\mu*f_c)(n)=1\}$, $f_c=f_A$, and $c$ is unique.
\end{proposition}
\begin{proof}
Suppose $t=\sum_{n\in A}1/(2^n-1)$ with $A$ infinite, and put $c_m=2^{m-1}\sum_{k\ge m}(f_A(k)-b_k)2^{-k}$. Then $c_1=\lfloor t\rfloor$, the number $c_m=2^{m-1}\lfloor t\rfloor-\sum_{k<m}(f_A(k)-b_k)2^{m-1-k}$ is an integer, and $f_A(m)=b_m+2c_m-c_{m+1}$. In $c_m=2^{m-1}\sum_{k\ge m}f_A(k)2^{-k}-2^{m-1}\sum_{k\ge m}b_k2^{-k}$ the second term is at most $1$ and the first is positive because $A$ is infinite; since $c_m$ is an integer, this implies $c_m\ge0$. Also $c_m\le\sum_{i\ge0}2\sqrt{m+i}\,2^{-(i+1)}=O(\sqrt m)$, and $\mu*f_c=\mathbf 1_A$. Conversely, given $c$, put $\mathbf 1_A=\mu*f_c$; then $f_c=f_A$ and $\sum_{m\le M}f_A(m)2^{-m}=\sum_{m\le M}b_m2^{-m}+c_1-c_{M+1}2^{-M}\to t$. Uniqueness follows from Lemma~\ref{lem:unique}, since the address determines the carry sequence.
\end{proof}

At $t=1/2$ the recurrence is \eqref{eq:E}, with $f_c(m)=\varepsilon_m+S_m$. The $C_2$ process reads it the other way round: it chooses $\mathbf 1_A$ digit by digit, so realizability holds by construction, and what remains is the consistency of the carries, which is Conjecture~\ref{conj}. M\"obius inversion is a bijection, so the proposition adds no freedom, and rationality cannot come from the simplest kind of structure in $f_A$.

\subsection{Pinning at a rational target}
Nothing in the $C_2$ process is special to $1/2$.  Let $0<t<1$ and write $t=\sum_{m\ge1}b_m2^{-m}$ in binary, taking either expansion if $t$ is dyadic.  Since $1/(2^1-1)=1>t$, every representation has $\varepsilon_1=0$.  Put
\[
S'_m=S_m+(1-b_m),\qquad X'_m=\sum_{i\ge0}S'_{m+i}2^{-(i+1)}.
\]

\begin{proposition}[Pinning at a rational target]\label{prop:target}
Suppose $t=\sum_{n\in A}1/(2^n-1)$ with $A$ infinite.  Then the carries of Proposition~\ref{prop:mobius} satisfy $c_1=0$, $c_2=b_1$, $c_m=\lfloor X'_m\rfloor$ for $m\ge2$, and
\[
\varepsilon_m+S'_m+c_{m+1}=1+2c_m\qquad(m\ge2).
\]
\end{proposition}
\begin{proof}
For $m\ge2$ we have $f_A(m)=\varepsilon_m+S_m$, so the relation $f_A(m)=b_m+2c_m-c_{m+1}$ of Proposition~\ref{prop:mobius} is the displayed equation.  At $m=1$ it reads $0=b_1+2c_1-c_2$ with $c_1=\lfloor t\rfloor=0$.  Writing $X_m$, $T_m=\sum_{i\ge0}\varepsilon_{m+i}2^{-(i+1)}$ and $B_m=\sum_{i\ge0}b_{m+i}2^{-(i+1)}$, the carry formula of that proposition gives $c_m=X_m+T_m-B_m=X'_m-(1-T_m)$.  Since $A$ is infinite, $0\le1-T_m<1$, so $c_m=\lfloor X'_m\rfloor$.
\end{proof}

The recurrence has exactly the form \eqref{eq:E}, with $S'$ in place of $S$ and caps $d(m)-2+(1-b_m)$.  Since the digits $b_m$ are known in advance, a window of $S'$ inside $[k+1,2k-1]$ still depends only on digits below $k$.  Lemmas~\ref{lem:floor}, \ref{lem:pin} and~\ref{lem:sat}, the $C_2$ process and Theorem~\ref{thm:c2} therefore carry over verbatim, with the final condition $c_2=b_1$.  Two degenerate outcomes are informative.  If \eqref{eq:E} fails at some depth with pinned carries, then $t$ is not a reciprocal-Mersenne sum over any infinite set: a representation would be the greedy one by Lemma~\ref{lem:unique}, and its carries would be the pinned values.  If $t$ is a finite subsum, then $1-T_m=1$ for large $m$ and the numbers $X'_m$ are eventually integers; this is the boundary case excluded above, windows are then saturated unless a carry equals its bound, and in every such case in the survey below the process stalls immediately after the prefix.

\subsection{A survey}
We ran the process to $N=10^6$ for every dyadic $a/2^K$ with $K\le7$, and for every reduced $p/q$ with $3\le q\le40$ and $q$ not a power of $2$, in the admissible range $0<t<E-1$.  For dyadic targets we used the non-terminating binary expansion; the window statistics depend on this choice.  In each case the greedy prefix of length $64$ was computed in exact rational arithmetic and the carry bound was computed with the caps $d(m)-2+(1-b_m)$.  As a check, the programme reproduces the run for $1/2$ exactly.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrcc@{}}
\toprule
targets & total & fail & finite & no stall & max window & max carry\\
\midrule
$a/2^K$, $K\le7$ & $77$ & $13$ & $0$ & $64$ & $21$--$28$ & $59$--$68$\\
$p/q$, $3\le q\le40$ & $277$ & $49$ & $7$ & $221$ & $20$--$32$ & $53$--$71$\\
\bottomrule
\end{tabular}
\caption{Rational targets run to $N=10^6$.  ``Fail'' means that \eqref{eq:E} fails with pinned carries within the first eight positions; ``finite'' means that the target is a finite subsum.  In every non-stalling run the density of the support on $(N/2,N]$ lies in $[0.498,0.502]$.}\label{tab:targets}
\end{table}

The $62$ excluded targets are proved not to be reciprocal-Mersenne sums over infinite sets; the smallest are $2/31$, $5/38$, $17/128$, $2/15$ and $5/37$.  The seven finite subsums are $1/3$, $2/5$, $1/7$, $1/15$, $10/21$, $1/31$ and $19/35$; for example $19/35=\tfrac13+\tfrac17+\tfrac1{15}$.  Different targets can give the same process: for instance $\tfrac12=\tfrac13+\tfrac16$ and the binary digits of $\tfrac16$ are those of $\tfrac12$ minus those of $\tfrac13$ without borrowing, so the processes for $\tfrac16$ and $\tfrac12$ coincide; the $285$ non-stalling runs give $212$ distinct processes.  No target is structurally distinguished: the three with the smallest maxima at $10^6$ ($21/128$, $3/16$, $61/128$, each $21$) have maxima $27$ or $28$ at $10^7$, like the others, and the counts of processes reaching windows $30$ and $32$ ($4$ and $1$) agree with Table~\ref{tab:tail}.

\begin{conjecture}[Universality]\label{conj:univ}
For every rational $t\in(0,1)$, either \eqref{eq:E} fails with pinned carries at some finite depth, or $t$ is a finite reciprocal-Mersenne subsum, or the $C_2$ process for $t$ never stalls.  In the last case $t=\sum_{n\in A}1/(2^n-1)$ for a unique infinite set $A$.
\end{conjecture}

Conjecture~\ref{conj} is the case $t=1/2$.  If Conjecture~\ref{conj:univ} holds, rational values of $X_A$ are abundant among the sampled targets: in the survey above they account for $285$ of $354$ admissible targets.  The evidence is the same as for $1/2$ and has the same limitation, namely that it does not identify a structural mechanism that could prevent stalls.

\subsection{Free prefixes}
The target need not be fixed in advance.

\begin{proposition}[Free prefixes give dyadic sums]\label{prop:freeprefix}
Let $K\ge1$ and let $A\subseteq\mathbb N_{\ge2}$ be infinite.  Suppose there are integers $c_m$, bounded by $O(\sqrt m)$, with $\varepsilon_m+S_m+c_{m+1}=1+2c_m$ for all $m>K$.  Then
\[
\sum_{n\in A}\frac1{2^n-1}=\sum_{m\le K}f_A(m)2^{-m}+2^{-K}\bigl(1+c_{K+1}\bigr),
\]
which is a dyadic rational.  Conversely, if the sum is a dyadic rational $a/2^K$, such carries exist, by Proposition~\ref{prop:target} applied to the non-terminating expansion.
\end{proposition}
\begin{proof}
For $m>K$ we have $f_A(m)=\varepsilon_m+S_m=1+2c_m-c_{m+1}$.  Multiplying by $2^{-m}$ and summing over $m>K$, the carries telescope to $c_{K+1}2^{-K}$.
\end{proof}

Hence Erd\H{o}s's question has a negative answer as soon as the $C_2$ process with the rule for $\frac12$, started after an \emph{arbitrary} finite prefix $\varepsilon_2,\dots,\varepsilon_K$, never stalls.  No consistency condition at $m\le K$ is needed.  This enlarges the family of candidates from one to $2^{K-1}$ for each $K$.

We tested this with $500$ uniformly random prefixes, $250$ with $K=20$ and $250$ with $K=40$, each run to $10^6$.  None stalled.  The implied sums are $500$ distinct dyadic rationals, for instance $106256707073/2^{40}$.  For each of them, the exact greedy expansion of the computed value reproduces the prefix and the next $40$ digits of the process, as uniqueness requires.  The statistics match those of $\frac12$: maximal windows between $20$ and $31$, maximal carries between $53$ and $74$, and densities between $0.4977$ and $0.5021$.  A probabilistic method over prefixes is the natural next step.  The prefix digits add random combinations of the periodic patterns $\mathbf 1_{n\mid m}$ to $S$, which might randomize the stall events.  The difficulty is that each prefix digit also changes every later digit of the process, so the averaging does not decouple.

\section{The process is a faithful decoder}\label{sec:typical}

Throughout this section $0<t<1$, the digits $b_m$ are a fixed binary expansion of $t$, and $S'$ is as in Section~\ref{sec:targets}.  Put $\kappa_t(q)=d(q)-2+(1-b_q)$ and
\[
\overline C_t(m)=\Bigl\lfloor\sum_{i\ge0}\kappa_t(m+i)\,2^{-(i+1)}\Bigr\rfloor .
\]
Since $S'_q\le\kappa_t(q)$ for every support, $\overline C_t(m)\ge\lfloor X'_m\rfloor$, so $\overline C_t$ is a valid carry bound for the process at $t$.  In this section $B$ denotes any valid carry bound, that is, any sequence with $B(m)\ge\overline C_t(m)$; the bound used in Section~\ref{sec:open} is one example.  For $k,l\ge1$ put
\[
W'_{k,l}=\sum_{i<l}S'_{k+1+i}\,2^{l-1-i},\qquad W^{\varepsilon}_{k,l}=\sum_{i<l}\varepsilon_{k+1+i}\,2^{l-1-i}.
\]
The window $[k+1,k+l]$ is pinned when $(W'_{k,l}\bmod 2^l)+B(k+l+1)\le2^l-1$, and the \emph{lookahead} $L_t(k)$ of the process at depth $k$ is the least such $l$.

\begin{lemma}[Pinning criterion]\label{lem:criterion}
Suppose $t=\sum_{n\in A}1/(2^n-1)$ with $A\subseteq\mathbb N_{\ge2}$ infinite, digits $\varepsilon$ and carries $c$.  Then for all $k,l\ge1$
\[
W'_{k,l}=2^l\,(c_{k+1}+1)-1-W^{\varepsilon}_{k,l}-c_{k+l+1},
\]
and the window $[k+1,k+l]$ is pinned if and only if
\[
B(k+l+1)\ \le\ W^{\varepsilon}_{k,l}+c_{k+l+1}\ \le\ 2^l-1 .
\]
\end{lemma}
\begin{proof}
Multiply the relation $\varepsilon_m+S'_m+c_{m+1}=1+2c_m$ of Proposition~\ref{prop:target} by $2^{k+l-m}$ and sum over $k+1\le m\le k+l$.  The left side gives $W^\varepsilon_{k,l}+W'_{k,l}+\sum_m c_{m+1}2^{k+l-m}$ and the right side gives $2^l-1+\sum_m 2c_m2^{k+l-m}$; the carry terms telescope to $2^lc_{k+1}-c_{k+l+1}$, which is the identity.  Put $v=W^\varepsilon_{k,l}+c_{k+l+1}$, so that $0\le v\le 2^l-1+B(k+l+1)$.  If $v\le 2^l-1$, the identity gives $W'_{k,l}\equiv 2^l-1-v\pmod{2^l}$ with $0\le 2^l-1-v<2^l$, and the pinning condition reads $2^l-1-v+B(k+l+1)\le 2^l-1$, that is, $v\ge B(k+l+1)$.  If $v\ge 2^l$, then $W'_{k,l}\equiv 2^{l+1}-1-v\pmod{2^l}$ with residue in $[2^l-B(k+l+1),\,2^l-1]$, and the window is not pinned.
\end{proof}

So a window fails to pin only if the next digits of the support, read as a binary number, lie within the carry bound of $0$ or of $2^l-1$.  This happens exactly when they begin with a long block of equal digits.

\begin{theorem}[Runs control the lookahead]\label{thm:runs}
Under the hypotheses of Lemma~\ref{lem:criterion}, suppose also that $\mathbb N_{\ge2}\setminus A$ is infinite.  For $k\ge1$ let $R(k)\ge1$ be the largest $R$ with $\varepsilon_{k+1}=\dots=\varepsilon_{k+R}$, and put $\Lambda_k=\max_{k<m\le2k}\lceil\log_2(B(m)+1)\rceil$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $R(k)+1+\Lambda_k\le k-1$, then the window of length $R(k)+1+\Lambda_k$ at depth $k$ is pinned; in particular $L_t(k)\le R(k)+1+\Lambda_k$.
\item If $l\le R(k)$ and the window of length $l$ is pinned, then $c_{k+l+1}=B(k+l+1)$ if $\varepsilon_{k+1}=0$, and $c_{k+l+1}=0$ if $\varepsilon_{k+1}=1$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Put $l=R(k)+1+\Lambda_k$; then $k+l+1\le 2k$, so $\lceil\log_2(B(k+l+1)+1)\rceil\le\Lambda_k$.  The digits $\varepsilon_{k+1},\dots,\varepsilon_{k+R(k)+1}$ contain both values, and each carries weight at least $2^{l-1-R(k)}=2^{\Lambda_k}\ge B(k+l+1)+1$ in $W^\varepsilon_{k,l}$.  A digit $1$ among them gives $W^\varepsilon_{k,l}\ge B(k+l+1)$, and a digit $0$ gives $W^\varepsilon_{k,l}\le 2^l-1-2^{\Lambda_k}\le 2^l-2-B(k+l+1)$, so $W^\varepsilon_{k,l}+c_{k+l+1}\le 2^l-1$ because $c_{k+l+1}\le B(k+l+1)$.  Lemma~\ref{lem:criterion} applies.  (ii) Here $W^\varepsilon_{k,l}$ is $0$ or $2^l-1$, and the criterion forces the stated extreme value of the carry.
\end{proof}

\begin{corollary}[The process decodes run-regular representations]\label{cor:decode}
Let $t=\sum_{n\in A}1/(2^n-1)$ with $A$ and $\mathbb N_{\ge2}\setminus A$ infinite, and suppose that $R(k)\le k-2-\Lambda_k$ for every $k>M_0$.  Then the $C_2$ process for $t$, started from the greedy prefix of length $M_0$, never stalls, and the support it produces is $A$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:unique} the greedy prefix is the prefix of $A$.  Suppose the process has produced the digits of $A$ below $k>M_0$.  Then the values $S'_q$ with $q\le2k-1$ are those of $A$, so the pinning tests are those of Theorem~\ref{thm:runs}, and by part~(i) some window inside $[k+1,2k-1]$ is pinned.  Its pinned value is $c_{k+1}$, because the true carries lie in $[0,B]$ (Lemma~\ref{lem:pin}).  The parity rule then returns $\varepsilon_k$ by Proposition~\ref{prop:target}.
\end{proof}

The run condition is mild: it fails at $k$ only if $(k,\,2k-\Lambda_k-2]$ lies entirely inside $A$ or entirely outside it.  For the bound $\overline C_t$ the quantity $\Lambda_k$ is small.

\begin{lemma}[Size of the carry bound]\label{lem:cbsize}
Let $D(x)=\max_{q\le x}d(q)$.  For $m\ge3$ one has $\overline C_t(m)<D(2m)$.  Consequently, for the bound $B=\overline C_t$, $\Lambda_k\le\log_2D(4k)+2=O(\log k/\log\log k)$.
\end{lemma}
\begin{proof}
For $m\le q<2m$ we have $\kappa_t(q)\le d(q)-1\le D(2m)-1$, so the terms with $i<m$ contribute less than $D(2m)-1$.  Using $\kappa_t(q)<2\sqrt q$, $\sqrt{a+j}\le\sqrt a+j/(2\sqrt a)$ and $\sum_{j\ge0}j2^{-(j+1)}=1$, the terms with $i\ge m$ contribute at most $2^{-m}(2\sqrt{2m}+1)<1$ for $m\ge3$.  Hence the sum is less than $D(2m)$.  The last statement follows from Wigert's bound $\log d(n)\le(\log2+o(1))\log n/\log\log n$.
\end{proof}

Let $\nu$ be the natural Bernoulli measure on $C_2\cap(0,1)$: the law of $\sum_{n\in A}1/(2^n-1)$ when the digits $\varepsilon_n$, $n\ge2$, are independent fair coin flips.  Since representations are unique, $\nu$ has no atoms.

\begin{theorem}[Almost every target]\label{thm:ae}
For $\nu$-almost every target $t$, with the carry bound $\overline C_t$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every $\delta>0$, $L_t(k)\le(1+\delta)\log_2k$ for all sufficiently large $k$;
\item there is $M_0$ such that the $C_2$ process for $t$, started from the greedy prefix of length $M_0$, never stalls and produces the representing set of $t$;
\item $\max_{M_0<k\le N}L_t(k)\le(1+o(1))\log_2N$ as $N\to\infty$.
\end{enumerate}
\end{theorem}
\begin{proof}
Almost surely $A$ and its complement are infinite.  For fixed $k$ and $r\ge1$, $\Pr(R(k)\ge r)=2^{1-r}$.  With $r_k=\lceil(1+\delta)\log_2k\rceil+1$ we get $\sum_k\Pr(R(k)\ge r_k)\le\sum_kk^{-1-\delta}<\infty$, so by the Borel--Cantelli lemma $R(k)<r_k$ for all large $k$, almost surely.  By Lemma~\ref{lem:cbsize}, $\Lambda_k=o(\log k)$.  Hence $R(k)+1+\Lambda_k\le(1+2\delta)\log_2k\le k-2$ for all large $k$, and Theorem~\ref{thm:runs}(i) gives~(i) after renaming $\delta$.  Taking $M_0$ beyond the last exceptional $k$, the hypothesis of Corollary~\ref{cor:decode} holds, which gives~(ii), and~(iii) follows from~(i).
\end{proof}

The theorem is stated for $\nu$, and its scope should be clear.  Since $\nu$ has no atoms, every countable set is $\nu$-null.  In particular the rational targets together have $\nu$-measure zero, so Theorem~\ref{thm:ae} says nothing directly about $1/2$ or any other rational.  What it does is make the stall heuristic rigorous for typical targets and, through Corollary~\ref{cor:decode}, identify what remains to be shown for $1/2$.  Whether $\nu$-null subsets of $C_2$ are also Lebesgue-null is not addressed here.  A matching lower bound also holds in the typical case.  Almost surely $R(k)\ge(1-\delta)\log_2k$ for infinitely many $k$, by the classical longest-run theorem, and by Theorem~\ref{thm:runs}(ii) the lookahead then exceeds $R(k)$ unless a carry takes an extreme value.

\subsection{Data and interpretation}
Lemma~\ref{lem:criterion} was checked on about $1.6\cdot10^7$ windows each for the targets $1/2$, $3/16$, $3/7$ and $8/19$ up to $3\cdot10^6$, with no disagreement.  The difference $L_t(k)-R(k)$ always lies in $[-1,8]$, and the mean run length is $2.00$, as for fair coin flips.  For $1/2$ the record lookahead $31$ at $k=43{,}177{,}919$ comes from a run of $27$ consecutive elements of $A_*$, which is also the longest run below $10^8$ (against $\log_210^8\approx26.6$ for fair coins).  Long lookaheads are thus long runs of the support, which explains the geometric tail in Table~\ref{tab:tail}.

The decoder results locate the difficulty precisely.  By Theorem~\ref{thm:c2}, non-stalling implies $\frac12\in C_2$.  Conversely, by Corollary~\ref{cor:decode}, if $\frac12=X_{A_*}$ with $A_*$ run-regular, then the process never stalls.  Up to that regularity condition, Conjecture~\ref{conj} is the membership question $\frac12\in C_2$ itself, and the pinning process adds no difficulty of its own.

\section{Structure and barriers}\label{sec:barriers}

This section collects structural facts that explain why the problem is delicate, and results showing why the most direct approaches cannot settle Conjecture~\ref{conj}.  A proof in either direction must use the fact that the divisor counts $f_A(m)$ come from a single set; Propositions~\ref{prop:absorb} and~\ref{prop:barrier} show that bounds on their size cannot replace this constraint.

\subsection{The base is critical}
For $q>1$ put $w_n(q)=1/(q^n-1)$ for $n\ge2$, let $C(q)$ be the set of its subsums, and put $g_n(q)=w_n(q)-\sum_{k>n}w_k(q)$.

\begin{proposition}[Criticality of $q=2$]\label{prop:critical}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $n\ge2$, $g_n(2)=\sum_{j\ge2}2^{-jn}\bigl(1-\frac1{2^j-1}\bigr)=\frac23\,4^{-n}\bigl(1+O(2^{-n})\bigr)>0$, while $w_n(2)\sim2^{-n}$.
\item Let $1<q<2$ and $N(q)=\min\{n\ge2:\ q^{-n}\le2-q\}$.  Then $g_n(q)\le0$ for all $n\ge N(q)$.  Consequently the subsums of $(w_n(q))_{n\ge N(q)}$ fill the interval $[0,\sum_{n\ge N(q)}w_n(q)]$, and membership of any $t$ in $C(q)$ is decided by the finitely many digits below $N(q)$.
\item For $q>2$, $g_n(q)\ge q^{-n}\bigl(1-\frac1{(q-1)(1-q^{-n-1})}\bigr)$, so every sufficiently deep level has a gap of relative size close to $(q-2)/(q-1)$.
\item If $t\in C(q_i)$ for a sequence $q_i\to2$, then $t\in C(2)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Expand $w_n(2)=\sum_{j\ge1}2^{-jn}$ and $\sum_{k>n}w_k(2)=\sum_{j\ge1}2^{-jn}/(2^j-1)$ and subtract; the term $j=1$ cancels.  (ii) We have $\sum_{k>n}w_k(q)>\sum_{k>n}q^{-k}=q^{-n}/(q-1)$ and $w_n(q)=q^{-n}/(1-q^{-n})$, so $g_n(q)<0$ once $q-1\le1-q^{-n}$, that is, $q^{-n}\le2-q$.  The weights decrease, so Kakeya's theorem~\cite{Kakeya} gives the interval.  (iii) Use $w_n(q)\ge q^{-n}$ and $\sum_{k>n}w_k(q)\le q^{-n}/\bigl((q-1)(1-q^{-n-1})\bigr)$.  (iv) Choose supports $A_i$ with $\sum_{n\in A_i}w_n(q_i)=t$, pass to a coordinatewise convergent subsequence with limit $A$, and apply dominated convergence with the majorant $1/((3/2)^n-1)$.
\end{proof}

So the Erd\H{o}s base sits exactly at a phase transition.  Below $2$ only finitely many levels have gaps; above $2$ every deep level has a gap of fixed relative size; at $2$ every level has a gap, but it is of second order.  This is why $C_2$ has positive measure and is nowhere dense.  Part~(iv) gives another route to Conjecture~\ref{conj}: certificates $\frac12\in C(q_i)$ for any sequence $q_i\uparrow2$ would suffice.  Compactness does not give the converse, and the set of good $q$ is not an interval near $2$, as the computation below shows.

For $q_j=2-2^{-j}$ one has $N(q_j)=j+1$, so $\frac12\in C(q_j)$ is a finite search over about $j$ levels.  With rigorous interval arithmetic at $6000$ bits we find that $\frac12\in C(q_j)$ for every $2\le j\le160$ except $j=13$.  For $j=13$ the search fails at level $7$: at base $2$ the residual after $\{2,3,6\}$ exceeds $w_7$ by only $\frac1{16002}$, the deformation at $q_{13}$ removes this margin, and the residual falls into the level-$7$ gap.  These certificates probe only about the first $j$ digits, so they are weaker evidence than the run to $10^8$.

\subsection{Self-similar supports give transcendental sums}
A natural way to build supports is recursively, by closing a finite seed under a dilation.  Such constructions never give rational sums.  Recall $f_A(m)=\#\{a\in A:a\mid m\}$ from Section~\ref{sec:targets}.

\begin{proposition}[Dilation-closed supports]\label{prop:mahler}
Let $d\ge2$ and let $A\subseteq\mathbb N_{\ge2}$ be nonempty with $dA\subseteq A$ and $A\setminus dA$ finite.  Then $\sum_{n\in A}1/(2^n-1)$ is transcendental.
\end{proposition}
\begin{proof}
Put $L_A(x)=\sum_{n\in A}x^n/(1-x^n)=\sum_{m\ge1}f_A(m)x^m$.  Splitting $A=(A\setminus dA)\cup dA$ gives $L_A(x)=L_A(x^d)+R(x)$, where $R=L_{A\setminus dA}$ is a rational function whose poles are roots of unity.

Next, $L_A$ is not a rational function.  Its coefficients are integers with $0\le f_A(m)\le d(m)=m^{o(1)}$, and $A$ is infinite, so the radius of convergence is $1$.  If $L_A$ were rational then, by Fatou's theorem on rational power series with integer coefficients \cite{Fatou,Salem}, it would be $P/Q$ with $P,Q\in\mathbb Z[x]$ and $Q(0)=1$.  All roots of $Q$ and their conjugates lie in $|x|\ge1$, so by Kronecker's theorem \cite{Kronecker} the reciprocal roots are roots of unity.  The coefficients would then be eventually quasi-polynomial, and, being $m^{o(1)}$, eventually periodic and hence bounded.  But for $b\in A$ the divisors $b,bd,\dots,bd^k$ of $bd^k$ all lie in $A$, so $f_A(bd^k)\ge k+1$.

A power series satisfying a rational Mahler equation is either rational or transcendental over $\overline{\mathbb Q}(x)$, by a theorem of Keiji Nishioka \cite{KeNishioka}; hence $L_A$ is transcendental over $\overline{\mathbb Q}(x)$.

Finally, we apply Mahler's theorem \cite{Mahler29} in the form stated in \cite[Theorem~3.1]{AdamczewskiMahler} (see also \cite{Nishioka}).  The equation $L_A(x^d)=L_A(x)-R(x)$ is a rational Mahler equation $f(x^d)=\mathcal R(x,f(x))$ with $\mathcal R(X,Y)=Y-R(X)=(B(X)Y-A(X))/B(X)$, where $R=A/B$ in lowest terms.  Its degree in $Y$ is $m=1<d$, and for $\Omega=(d)$ every pair $(\Omega,\alpha)$ with $0<|\alpha|<1$ is admissible \cite[Remark~1.3]{AdamczewskiMahler}.  The resultant in $Y$ of the numerator and the denominator is $\pm B(X)$, so $\alpha$ is a regular point in the sense of \cite[Definition~1.7]{AdamczewskiMahler} exactly when $B(\alpha^{d^k})\neq0$ for all $k\ge0$.  For $\alpha=\frac12$ this holds, because the zeros of $B$ are roots of unity and $\alpha^{d^k}=2^{-d^k}$ is not.  The theorem therefore gives $\operatorname{tr.deg}_{\overline{\mathbb Q}}L_A(\tfrac12)=\operatorname{tr.deg}_{\overline{\mathbb Q}(x)}L_A(x)=1$, that is, $L_A(\frac12)=\sum_{n\in A}1/(2^n-1)$ is transcendental.
\end{proof}

For example, the sum over $A=\{b\,2^k:b\in B,\ k\ge0\}$ is transcendental for every finite nonempty $B\subseteq\mathbb N_{\ge2}$.  Any rational example must therefore avoid this kind of recursive self-similarity.  The candidate $A_*$ does avoid it: $6\in A_*$ but $12\notin A_*$.

\subsection{Lower bounds are absorbed}
Attempts at irrationality often show that rationality forces large divisor counts, and hence large carries, and then look for a contradiction. Lower bounds on $f$ never produce one.

\begin{proposition}[Lower bounds are absorbed]\label{prop:absorb}
Let $b\in\{0,1\}^{\mathbb N}$ be arbitrary, let $m_0\ge1$, and let $D_m\ge0$ be integers ($m\ge m_0$) with $\sum_mD_m2^{-m}<\infty$. Put $V_m=\sum_{i\ge0}D_{m+i}2^{-(i+1)}$. For every integer $\gamma\ge V_{m_0}$ the carries $c_{m_0}=\gamma$ and $c_m=\lceil V_m\rceil$ $(m>m_0)$ satisfy $c_m\ge0$, $c_m2^{-m}\to0$ and
\[
f_c(m)=b_m+2c_m-c_{m+1}\ \ge\ D_m\qquad(m\ge m_0).
\]
\end{proposition}
\begin{proof}
For $m\ge m_0$ we have $c_m\ge V_m$ and $c_{m+1}<V_{m+1}+1$, so $2c_m-c_{m+1}>2V_m-V_{m+1}-1=D_m-1$, hence $2c_m-c_{m+1}\ge D_m$ and $f_c(m)\ge D_m$. Finally $c_m2^{-m}\le(V_m+1)2^{-m}\to0$.
\end{proof}

So lower bounds constrain a solution beyond $m_0$ only through the single number $c_{m_0}$, at no cost: any solution with $f_c\ge D$ has $c_m\ge V_m-1$. A contradiction with rationality must use the exact values imposed by the realizability condition $\mu*f\in\{0,1\}$.

\subsection{Upper bounds need prime pairs}
Call a depth $k$ \emph{uniformly cap-certified} if there is a right endpoint
$e\in[k+1,2k-1]$ and a valid carry bound $C\ge2$ such that the window $[k+1,e]$ is pinned
for every choice of values satisfying the pointwise caps
\[
0\le S_q\le d(q)-2\qquad(k+1\le q\le e).
\]
Thus the certificate uses only the caps, not the compatibility relations among the $S_q$ that
come from a single Boolean support.

\begin{proposition}[Prime-pair barrier]\label{prop:barrier}
Let $k\ge7$. If depth $k$ is uniformly cap-certified, then $(k,2k)$ contains a prime $q$ such that $(q+1)/2$ is also prime.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:sat}, a window $[k+1,e]$ with $e\le2k-1$ is pinned for every admissible
choice under the caps only if the recursion
\[
g_{e+1}=C,\qquad g_i=\left\lfloor\frac{d(i)-2+g_{i+1}}2\right\rfloor
\]
reaches $0$ at some $i\in[k+1,e]$; since $C\ge2$, this does not happen at $i=e$.  If
$g_{i+1}\ge1$ and $g_i=0$, then $d(i)=2$ and $g_{i+1}=1$, so $i$ is prime.  Moreover
$g_{i+1}=1$ with $g_{i+2}\ge1$ forces $d(i+1)\le4$.  As $i>7$ is an odd prime,
$(i+1)/2$ is prime.
\end{proof}

Consequently, a proof of non-stalling that uniformly certifies each sufficiently large depth
using only the pointwise caps would put a prime $q$ with $(q+1)/2$ also prime in every
interval $(k,2k)$.  This is an open two-linear-form prime-pair problem; even infinitude of such
pairs is not known.  The proposition is intentionally limited to this uniform certificate class:
it does not rule out more adaptive arguments that use additional arithmetic information.

Together, Propositions~\ref{prop:absorb} and~\ref{prop:barrier} delimit two natural one-sided
approaches.  Lower bounds on the divisor-channel counts can be absorbed into larger carries,
while the strongest uniform upper-bound certificates run into an open prime-pair problem.
A proof of the full half-sum conjecture therefore appears to require compatibility among the
counts $S_m$ arising from a single Boolean support, rather than only their pointwise magnitudes.

\subsection{A one-sided route, and why carry overflow cannot supply it}
Proposition~\ref{prop:barrier} says that pointwise caps cannot prove non-stalling, and Theorem~\ref{thm:runs} says what a stall means.  So a proof needs a weak, one-sided input: in each interval $(k,2k)$ the support must be non-constant.  The following sufficient condition depends only on digits already fixed.

\begin{proposition}[A Diophantine sufficient condition]\label{prop:dioph}
For the process at a target $t$ with valid carry bound $B$, put
\[
Y_k=\sum_{i=0}^{k-2}S'_{k+1+i}\,2^{-(i+1)},
\]
which depends only on the digits below $k$.  If the process stalls at a depth $k$ with $B(2k)<2^{k-1}$, then
\[
0<2^{k-1}\bigl(\lceil Y_k\rceil-Y_k\bigr)\le B(2k).
\]
Consequently, with $B=\overline C_t$, the process never stalls after depth $k_0$ provided that $\lceil Y_k\rceil-Y_k\ge2^{-(1-\delta)k}$ for all $k>k_0$, for some fixed $\delta>0$.
\end{proposition}
\begin{proof}
A stall means in particular that the window of length $l=k-1$ is not pinned, so $W'_{k,l}\bmod2^l\ge2^l-B(2k)>0$, where $W'_{k,l}=2^lY_k$.  The quantity $2^l(\lceil Y_k\rceil-Y_k)=2^l-(W'_{k,l}\bmod2^l)$ therefore lies in $(0,B(2k)]$.  The last statement follows from Lemma~\ref{lem:cbsize}, since $\log_2\overline C_t(2k)=o(k)$.
\end{proof}

The condition asks only that an explicit dyadic rational, built from digits already fixed, is not exponentially close to an integer from below.  It is much weaker than any randomness statement.  A natural hope is to obtain it by contradiction: a stall forces a constant run of the support (Theorem~\ref{thm:runs}), and one might expect a long run to push the carries past their proven bound.  That cannot happen.

\begin{proposition}[Runs are excluded only by parity]\label{prop:parity}
Let $0\le S'_m\le\kappa_t(m)$ be arbitrary, and let $B$ satisfy $B(m)=\lfloor(\kappa_t(m)+B(m+1))/2\rfloor$ on an interval $[a,e]$.  Fix $\varepsilon\in\{0,1\}$ and $c_{e+1}\in[0,B(e+1)]$, and run the carry relation backwards with constant digit $\varepsilon$:
\[
c_m=\tfrac12\bigl(S'_m+c_{m+1}+\varepsilon-1\bigr).
\]
As long as each $S'_m+c_{m+1}+\varepsilon-1$ is even, every $c_m$ is an integer in $[0,B(m)]$.  For $t=1/2$, in a representation, at a prime $q$ inside a constant run of digit $\varepsilon$ one has $c_{q+1}\equiv1-\varepsilon\pmod2$ and $c_q=\lfloor c_{q+1}/2\rfloor$.  If moreover $q+1=2p$ with $p$ prime also lies in the run, then $c_{q+2}+\varepsilon_p\equiv 2+\varepsilon\pmod4$.
\end{proposition}
\begin{proof}
An even integer $\ge-1$ is $\ge0$, which gives $c_m\ge0$.  Also $c_m\le(\kappa_t(m)+B(m+1))/2$, and since $c_m$ is an integer it is at most $B(m)$.  At a prime $q$ we have $S_q=0$, hence $S'_q=0$ for $t=1/2$, and the relation reads $\varepsilon+c_{q+1}=1+2c_q$, which gives both parity statements.  At $2p$ we have $S'_{2p}=1+\varepsilon_p$, because the divisor channels $j=2$, $j=p$ and $j=2p$ contribute $\varepsilon_p$, $\varepsilon_2=1$ and $\varepsilon_1=0$.  Combining the relation at $2p$ with the parity requirement for $c_{2p}$ at $q$ gives the congruence modulo~$4$.
\end{proof}

So a constant run, read backwards, never violates the carry bound; it can fail only a parity condition.  Each prime in the run contributes one parity bit, and each prime pair $(2p-1,2p)$ a condition modulo~$4$ involving $\varepsilon_p$.  A contradiction would require control of the carries modulo small powers of $2$ at primes in every interval $(k,2k)$, which depend on the whole future of the sequence, and the prime-pair conditions would in addition need prime pairs in every dyadic interval.  In the process for $1/2$ up to $3\cdot10^6$ the carries average $0.47$ of the bound and meet it only where the bound is small, so size arguments have no room to act.

Two further heuristics fail on the data.  A descent through the doubling channel, in which a long window at depth $k$ would force one near $k/2$, is not supported: up to $10^7$, windows of length at least $14$ occur at $\lfloor k/2\rfloor$ with frequency $1.65\cdot10^{-3}$ after one at $k$, against $1.69\cdot10^{-3}$ overall.  A coupling argument fails because the order-$r$ supports do not re-merge with $A_*$ after they separate (Section~\ref{sec:open}).

\section*{Acknowledgements}
The author thanks the maintainers of the Erd\H{o}s Problems database and the authors of the
public Plectis research record for making comparison and attribution unusually transparent.
The computational claims in this paper are accompanied by source code and machine-readable
certificates.

\section*{Data and code availability}
All computations used in the theorem statements are exact.  The ancillary archive contains
the pinning and reset implementations, the exhaustive-scan programs and the complete run-length histograms for every $2\le r\le30$
(including the block-parallel scanner \texttt{pin\_par.c} and the prefix checker \texttt{cert\_prefix.py}),
the full-series process, the rational-target programs \texttt{c2t.c} and \texttt{c2g.c} with their survey outputs, the run-lemma checker \texttt{runs\_check.c}, the reset-gap program \texttt{reset.c} and propagation checker \texttt{propcheck.py}, the base-$q$ certifier \texttt{qcert.py}, the free-prefix programs \texttt{c2pre.c} and \texttt{prefixes.py} with their outputs, and the scripts used for the tables.  The large-scan certificate records
the compiler, machine description and SHA-256 digests needed to identify the audited files.

\section*{Use of AI tools}
This paper was prepared with AI assistance, using tools from Orchestration AI, Anthropic, OpenAI
and Orly AI.  They were used for writing and running code, drafting text and checking proofs.
All computations are exact and can be reproduced from the ancillary archive.  The author has
reviewed the content and takes full responsibility for it.

\end{document}